\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Hidden profit under consistent local ranking laws},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 91G15, 60C05, 90C27, 06A05},
  pdfkeywords={ranking markets, arbitrage, consistent marginals, linear ordering polytope}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{minimizers}{18}{%
  \ifstrequal{#1}{orders}{720}{%
  \textbf{[MISSING VAL: #1]}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{minimizers}{eighteen}{%
  \ifstrequal{#1}{orders}{seven hundred twenty}{%
  \textbf{[MISSING WORD: #1]}}}%
}

\title[Hidden profit under consistent local ranking laws]{Hidden profit under consistent local ranking laws}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 28, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $4$ of $4$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/hidden-profit-under-consistent-local-rankings}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
A bet pays one if one name finishes ahead of another. Suppose every group of at most $k$ names has a probability law on its strict rankings that prices all quoted pairs in the group, and these laws agree under restriction. For every fixed $0<d<1$ and every sufficiently large $n$, we construct a market on $n$ names satisfying this requirement for $k=\lfloor dn\rfloor$. One portfolio with total absolute position one earns at least $1/(2W)$ in every ranking, where $W>0$ depends only on $d$. Prices lie strictly between zero and one. Trading permits long and short positions without costs. The construction encodes inconsistent modular equations in bits and corrects a signed measure so that every required marginal is nonnegative. The explicit size threshold is very large and the profit bound very small. Companion page and archive: \url{https://mathdiscoveries.org/results/hidden-profit-under-consistent-local-rankings}.
\end{abstract}

\maketitle

\section{Introduction and main results}
If one probability law on the finishing order prices every bet, any portfolio earns zero on average under that law. It cannot win in every order. For example, ask to see joint laws for all groups containing at most $99\%$ of the names. Ask also that the law on each overlap be exactly the same whichever group supplied it. A portfolio can still win in every order. Its minimum profit per unit stake need never approach zero as the market grows.

Take $n$ names. All $n!$ strict rankings are possible. Write $[i\prec j]$ for the indicator that $i$ finishes ahead of $j$. The market quotes a set $E$ of unordered pairs of distinct names at prices $0<p_{ij}<1$ with $p_{ji}=1-p_{ij}$. A portfolio has real positions $x_{ji}=-x_{ij}$, with unrestricted buying and selling and no transaction costs. Choose one orientation per quoted pair. Size and profit are
\[
 \|x\|_1=\sum_E |x_{ij}|,\qquad
 \Pi_x=\sum_E x_{ij}([i\prec j]-p_{ij}).
\]
In a $k$-consistent model every set of at most $k$ names has a probability law on its strict rankings. Every quoted pair in the set has the prescribed probability. Restriction to any subset gives exactly its assigned law, including on unquoted comparisons. For any integer $0\le j\le k$, retaining only the laws on sets of size at most $j$ gives a $j$-consistent model for the same market. For each market admitting a $k$-consistent model and each portfolio of size one, take the minimum of $\Pi_x$ over all rankings. Let $G^*(n,k)$ be the supremum of these minima. Write $H^*(d)=\limsup_{n\to\infty}G^*(n,\lfloor dn\rfloor)$.

\begin{theorem}[Fixed fractions]\label{thm:main}
For every real $0<d<1$ the constants below satisfy $W>0$. For each integer $n\ge n_0$ there is a market with a $\lfloor dn\rfloor$-consistent model and a single portfolio of size one earning at least $1/(2W)$ in every ranking. In particular $G^*(n,\lfloor dn\rfloor)\ge 1/(2W)$.
\end{theorem}

\begin{corollary}[Uniform lower bound]\label{cor:tail}
For each real $0<d<1$ there are $b>0$ and an integer $n_1$ such that $G^*(n,\lfloor dn\rfloor)\ge b$ for all integers $n\ge n_1$.
\end{corollary}

\begin{corollary}[Limiting bounds]\label{cor:lim}
For each real $0<d<1$, with $W$ as in Theorem~\ref{thm:main},
\[
 0<1/(2W)\le\liminf_{n\to\infty}G^*(n,\lfloor dn\rfloor)\le H^*(d).
\]
\end{corollary}

\begin{corollary}[No threshold]\label{cor:threshold}
There is no real $d_0<1$ for which $H^*(d)=0$ for every $0<d<1$ with $d>d_0$.
\end{corollary}

\begin{proposition}[A ceiling]\label{prop:core}
For $n\ge2$ and $1\le k\le n$,
\[
 G^*(n,k)\le\frac{(n-k+1)(n-k)}{n(n-1)}.
\]
\end{proposition}

\begin{proposition}[Small markets]\label{prop:small}
For $2\le k\le n\le6$ the least upper bound of the attainable minimum profits is
\[
 G^*(n,k)=\begin{cases}
 1/3 & k=2,\quad 3\le n\le6,\\
 1/18 & (n,k)=(6,3),\\
 0 & \text{otherwise}.
 \end{cases}
\]
\end{proposition}

\begin{proposition}[Cycle prices]\label{prop:cycle}
Suppose the quoted pairs form exactly a directed cycle through the $n$ names with common forward price $1-\eta$, where $0<\eta<1$. For $n\ge4$ there is an $(n-1)$-consistent model exactly when $1/n\le\eta\le1-1/n$.
\end{proposition}

\begin{proposition}[Triangle prices]\label{prop:triangle}
If the quoted pairs form a directed triangle on three names with common forward price $1-\eta$ and $0<\eta<1$, the market admits a level-two model.
\end{proposition}

Agreement on missing chords constrains long cycles. At level three the first positive gap occurs on six names. Write $p$ for the vector of positions of three names followed by their three partners. Charge one for each success against a different partner and subtract one for each success against one's own partner.

\begin{paperbox}[H]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: The least score over six-name rankings\ }},
  labelposition=topline
]
from itertools import permutations
def score(p):
    return sum(1 if i != j else -1
               for i in range(3) for j in range(3)
               if p[i] < p[3+j])
assert min(map(score, permutations(range(6)))) == -1
\end{Verbatim}
\end{paperbox}

Local triple laws can price this score at $-3/2$ in the limit. Scaling up calls for a different construction. First, we build a signed law under which a quadratic cost has mean zero despite a positive minimum. Second, we correct all required marginals at once and express the cost by comparisons.

\section{Conventions and parameters}
Reversing an orientation preserves the summand. At levels zero and one price matching is vacuous. The empty set has a unique order. For $n\ge2$ buying a single bet with price tending to zero gives $G^*\ge0$ even under global laws. The triangle inequality for absolute values gives $G^*\le1$. For fewer names take the empty supremum to be zero. The corollaries follow by setting $b=1/(2W)$ and $n_1=n_0$, taking tail infima and testing $d=(1+\max(0,d_0))/2$.

Fix $0<d<1$. Let $q$ be the smallest prime greater than $K$ and $T$ the least power of two strictly greater than $P^{2a+2}$, as follows.
\[
\begin{gathered}
 s=\lceil 8/(1-d)\rceil,\quad a=10^9,\quad \beta=10^{-8},\quad
 K=64s,\quad D=128s/\beta,\quad C=DK,\quad B=K!,\\
 P=(1000asBCq)^{100s},\quad L=P^{2a},\quad h=\log_2(2T),\quad b_0=5(PL+h),\\
 R=(6+q)(4T+2CPL/\beta)+Bq,\quad U=7(h+2CPL/\beta),\quad V=24(C+1),\\
 c=UV+1,\quad H=VR^2,\quad Z=8R^2+5Hb_0,\quad W=Z+2c(Z+1),\\
 N_0=6\left\lceil\max\{10^6,16R^2,(2c+1)s,12s\}/6\right\rceil,\quad n_0=b_0N_0+2c+1 .
\end{gathered}
\]
These choices make $W$ positive. The large constants pay for two different requirements. The number of fair bits must dwarf the description of the residuals, and the score must still charge sufficiently for every departure from an intended order. At fixed $d$ both costs per block are bounded independently of the number of blocks.
Throughout, $N\ge N_0$ is a multiple of six. Write
\[
 M=5N,\qquad J=PM,\qquad \epsilon=1/s,\qquad
 \gamma=10^{-7},\qquad u=P^{1-a}.
\]
All constants other than $N,M,J$ and the lengths derived from them can depend on $d$. We use
$e(t)=\exp(2\pi i t)$, the torus $\mathbb{T}=\mathbb{R}/\mathbb{Z}$ with normalized Lebesgue measure, and $\|t\|_{\mathbb{T}}$ for distance to the nearest integer.

For reference, the following coarse bounds all follow from the single choice of $P$. With $X=1000asBCq$, each of $2,s,a+1,B,C,q,1/\beta$ is at most $X$, and $s\ge9$. Thus
\[
 \max\left\{\begin{array}{l}64BC,\ 16s^4(a+1)^2,\ 2^{2s}8B^2s,\ 2s(2a+200),\\
 7q,\ 2C^2(2a+11),\ 2Bq,\ 2C/\beta\end{array}\right\}
 \le X^{2s+8}<P.
\]
All signed expectations here mean finite sums against real weights of total mass one, with no requirement that the weights be nonnegative.

\section{Proof of the fixed-fraction theorem}

\subsection{A signed law for modular equations}

We first choose $4N$ sets $S_l$ of six indices in $[N]$, each index used 24 times. Write $r=\lfloor N/10^5\rfloor$. Require any $j$ rows with $1\le j\le 2r$ to cover more than $4j$ indices. To see existence, take 24 independent uniform permutations, each split into consecutive groups of six. For given rows and a given set of $4j$ indices, the probability that all their entries lie in the set is at most $(4j/N)^{6j}$, by sampling without replacement in each permutation. A union bound for size $j$ is at most
\[
 {4N\choose j}{N\choose 4j}(4j/N)^{6j}
 \le (64\exp(5)j/N)^j.
\]
The geometric sum with ratio $64\cdot3^5/50000<1/3$ is less than one. In such a union more than $2j$ indices occur exactly once, by counting the $6j$ entries. Hence if $F$ is the row incidence matrix over $\mathbb{F}_q$, then
\[
 0<|\operatorname{supp}\lambda|\le2r
 \quad\Longrightarrow\quad
 |\operatorname{supp} F^\top\lambda|>2|\operatorname{supp}\lambda|.
 \tag{1}
\]

Choose $b\in\mathbb{F}_q^{4N}$ such that every $x\in\mathbb{F}_q^N$ violates at least $N$ equations of $Fx=b$. For uniform $b$, the probability that some $x$ matches at least $3N$ rows is at most $q^N2^{4N}q^{-3N}<1$. Here and below finite choices satisfying the specified tests may be taken lexicographically first.

Define a real signed measure $\sigma$ on $\mathbb{F}_q^N$ by its Fourier moments, with $\chi_v(x)=e(v\cdot x/q)$,
\[
 \mathbb{E}_\sigma\chi_v=
 \begin{cases}
 e(\lambda\cdot b/q)&v=F^\top\lambda,\quad|\operatorname{supp}\lambda|\le r,\\
 0&\text{if there is no such representation}.
 \end{cases} \tag{2}
\]
Equation (1) gives uniqueness. Finite character orthogonality gives the measure by inversion, with real entries by conjugate symmetry, total mass one, and $\sum_x|\sigma(x)|\le q^N$ since every point mass has modulus at most one.

Call a function of $x$ of degree at most $r$ if it is a sum of functions each depending on at most $r$ coordinates, equivalently a linear combination of characters of support size at most $r$. We have
\[
           \mathbb{E}_\sigma |f|^2\ge0
              \qquad(\deg f\le r).                         \tag{3}
\]
Indeed, on the character indices of support size at most $r$, relate $v,w$ if $v-w$ has a representation in (2). Two successive representations add to one of weight at most $2r$. Its image has weight at most $2r$, so (1) forces the sum to have weight at most $r$. This proves transitivity, and the phases multiply along the relation by uniqueness. Each equivalence class therefore gives a rank-one positive semidefinite block in the matrix $(\mathbb{E}_\sigma\chi_v\overline{\chi_w})_{v,w}$, with zeros across classes. This proves (3).

In particular every marginal on at most $r$ coordinates is a probability, by applying (3) to point indicators. On $S_l$ the equation holds almost surely by (2), since the expectation of $e(((Fx)_l-b_l)/q)$ is one. Take representatives in $\{0,\ldots,q-1\}$ and set
\[
 z_i(x)=x_i\ (i\le N),\qquad
 z_{N+l}(x)=\left\lfloor\frac{\sum_{i\in S_l}x_i}{q}\right\rfloor .
\]
Each $z_i$ uses at most six coordinates and lies in $[0,q-1]$. For integer $w\in\mathbb{Z}^M$ put
\[
 \mathcal F(w)=\sum_{l=1}^{4N}
     \left(\sum_{i\in S_l}w_i-qw_{N+l}-B b_l\right)^2 .
\]
Then
\[
 \mathcal F(w)\ge N\quad\text{for every integer }w,
 \qquad \mathbb{E}_\sigma\mathcal F(Bz(x))=0.                \tag{4}
\]
The first inequality follows by reducing modulo $q$ and multiplying the first $N$ coordinates by $B^{-1}$ in the field, since $q>K$. Every failed equation has a nonzero integer residual, so it costs at least one. For the expectation, each square vanishes on its six-coordinate marginal.

\subsection{An integer matrix that spreads frequencies}

The role of $B$ is twofold. It preserves the modular obstruction in (4) and absorbs small denominators in the following separation argument. We will need the conclusion even when the set of observed bits is chosen after the matrix is known.

We use a nonnegative integer matrix $A$ of size $M\times J$, with column sums at most $C$ and row sums at most $2CP/\beta$. Its needed property is
\[
 \#\{i:\|B\theta_i\|_{\mathbb{T}}>u\}\ge\beta M
 \quad\Longrightarrow\quad
 \#\{j:\|(A^\top\theta)_j\|_{\mathbb{T}}\le u/(2B)\}<\epsilon J
 \quad(\theta\in\mathbb{T}^M).                              \tag{5}
\]

For existence, draw independent columns, each the sum of $D$ independent terms $k\,\mathbf e_i$, with $i$ uniform on $[M]$ and $k$ uniform on $[K]$, independently. Let $m=\lceil32BC/u\rceil$. On the grid of mesh $1/m$, consider a vector $v$ with at least $\beta M/2$ coordinates satisfying $\|Bv_i\|_{\mathbb{T}}>u/2$. The chance a column misses all these indices is at most $\exp(-D\beta/2)\le\epsilon/64$. Otherwise condition on the indices and all coefficients except that of the first hit. Its $K$ possible contributions are pairwise separated by more than $u/(2B)$ on the circle. Indeed each positive difference of multipliers divides $B$, and a distance at most $u/(2B)$ would imply $\|Bv_i\|_{\mathbb{T}}\le u/2$. Thus at most four choices put the column sum at distance at most $u/B$ from zero. The probability is at most $\epsilon/64+4/K<\epsilon/8$, including misses.

With positive probability, at every such grid vector fewer than $\epsilon J/2$ columns have distance at most $u/B$. For $J$ independent indicators with success probabilities at most $p$ and any $t\ge0$, the probability that their sum is at least $(p+t)J$ is at most $\exp(-2t^2J)$. The log moment generating function of a centered indicator has second derivative at most $1/4$ (a tilted Bernoulli variance), so it is at most the squared argument divided by eight. Apply the exponential Markov inequality with argument $4t$. Here $p=\epsilon/8$ and $t=3\epsilon/8$, so $2t^2\ge\epsilon^2/4$. The union bound is at most $m^M\exp(-\epsilon^2 J/4)<1$, since
$\log m\le(a+1)\log P\le(a+1)\sqrt P<P/(4s^2)$.
Rounding each coordinate to the grid changes a column phase by at most $C/m$ and a $B$-multiple by at most $B/m$. Consequently for the drawn matrix the conclusion of (5) holds even with $\beta M/2$ in the premise.

Zero out every row of sum greater than $2CP/\beta$. There are fewer than $\beta M/2$ such rows if any, by the total column sum. Applying the preceding result with the corresponding coordinates of $\theta$ zeroed proves (5). This construction needs only the finite grid test before deleting rows.

\subsection{Encoding with bits and estimating the allowed marginals}

There are $J$ groups of $L$ independent fair bits. Let $Y_j$ be the number of ones in group $j$ minus $L/2$. Independently use the signed law $\sigma$ for $x$, and define
\[
                      t=Bz(x)-AY .
\]
Encode each $t_i$ by the $h$ ordinary binary digits of $t_i+T$. This is possible since $Bq+CPL/\beta<T$. Write $\nu$ for the resulting signed law on $JL+Mh=b_0N$ bits. In particular the integer vector $w=t+AY$ always equals $Bz(x)$ under this encoding.

Expose any set of at most $(1-4\epsilon)JL$ of the fair bits, fixing their values arbitrarily. Conditional masses below are divided by the common probability of that exposure, which is positive. We estimate the signed conditional mass of \emph{every full value} of $t$, even though a group of names might reveal only some of its digits. Write $\ell_j$ for the number of unexposed bits of group $j$, and $Y=y^0+y$, where $y^0$ is the observed count vector minus $L/2$ coordinatewise and $y_j$ are independent binomials with parameters $(\ell_j,1/2)$. At least $3\epsilon J$ groups have $\ell_j\ge\epsilon L$, by the number of unexposed bits. Call their index set $I$.

The signed law $\nu$ and the correction law $\rho$ of the next subsection each assign mass $2^{-m}$ to any prescribed values of $m$ fair bits. Both draw those bits independently and uniformly. Even a rare exposure must yield nonnegative marginals after correction. We need the uniform estimate
\[
                  \nu(t\mid\text{exposure})\ge -P^{-(a+70)M}.        \tag{6}
\]
We give details since nonnegativity on rare exposures is essential.

\subsubsection{Fourier representation}

Let $g(y)$ be the square root of the probability of $y$, extended by zero to $\mathbb{Z}^J$, and $\widehat g(\omega)=\sum_y g(y)e(-\omega\cdot y)$. Its squared modulus integrates to one. For fixed $t,x$, define
\[
 f_x(\omega)=\int_{\mathbb{T}^M}
 \widehat g(\omega+A^\top\theta)
 e\big(\theta\cdot(Bz(x)-t-Ay^0)\big)\,d\theta.
\]
Integrating the finite sum term by term keeps precisely those $y$ with $Ay=Bz(x)-t-Ay^0$. Orthogonality in $\omega$ now gives
\[
 \nu(t\mid\text{exposure})=\int_{\mathbb{T}^J}
                             \mathbb{E}_\sigma |f_x(\omega)|^2\,d\omega .
 \tag{7}
\]

For $\xi\in\mathbb{T}^J$, declare it good if at most $\epsilon J/2$ coordinates $j\in I$ have $\|\xi_j\|_{\mathbb{T}}>u/(8B)$. The bad set satisfies
\[
 \int_{\rm bad}|\widehat g(\xi)|^2d\xi
 \le 2^J\left(8B^2s/P^2\right)^{\epsilon J/2}
 \le P^{-(2a+200)M}.                                        \tag{8}
\]
To verify this, the probability density $|\widehat g|^2$ factors over groups. For a binomial mass $p_i=2^{-\ell}{\ell\choose i}$, with zeros outside its range,
\[
 \sum_i(\sqrt{p_i}-\sqrt{p_{i-1}})^2
 \le\sum_{i=0}^{\ell+1}\frac{(p_i-p_{i-1})^2}{p_i+p_{i-1}}
 =\frac{2}{\ell+1}.
\]
Indeed $p_i+p_{i-1}$ is twice the binomial mass for $\ell+1$, and the difference divided by the sum is $(\ell+1-2i)/(\ell+1)$. By orthogonality the left side is the expectation of $|1-e(\xi_j)|^2$, which dominates $16\|\xi_j\|_{\mathbb{T}}^2$. Each exceptional-coordinate probability in $I$ is thus at most $8B^2s/P^2$. A subset union bound gives (8), using $2^{2s}8B^2s\le P$ and $P/(2s)\ge2a+200$.

\subsubsection{Concentration along each integral}

For a fixed $\omega$ let $D_\omega$ consist of the $\theta$ for which $\omega+A^\top\theta$ is good. Any two members $\theta,\theta_0$ have at least $2\epsilon J$ common nonexceptional coordinates in $I$, so (5) implies
\[
 \#\{i:\|B(\theta_i-\theta_{0i})\|_{\mathbb{T}}>u\}<\beta M.   \tag{9}
\]
If nonempty, fix any $\theta_0$ in this set. Since multiplication by $B$ preserves uniform measure on the circle, a union over exceptional coordinates shows
\[
 |D_\omega|\le 2^M(2u)^{(1-\beta)M}\le P^{-(a-12)M}.         \tag{10}
\]
The bound includes the empty case. The last inequality uses
$(a-1)(1-\beta)-1\ge a-12$ and $P\ge4$.

Write $m_\omega,n_\omega$ for the integrals of $|\widehat g(\omega+A^\top\theta)|$ over $D_\omega$ and its complement, respectively. By Cauchy--Schwarz, translation invariance in $\omega$, (8) and (10),
\[
 \int m_\omega^2\,d\omega\le P^{-(a-12)M},\qquad
 \int n_\omega^2\,d\omega\le P^{-(2a+200)M}.                \tag{11}
\]

Restrict $f_x$ to the good integral and remove the unit phase $e(\theta_0\cdot Bz(x))$. The remaining $x$-dependent factor in its integrand is
\[
            \prod_{i=1}^M e\big(B(\theta_i-\theta_{0i})z_i(x)\big).
\]
Retain the fewer than $\beta M$ exceptional factors of (9) intact. For each other factor write it as $1+\delta_i(x)$, where $|\delta_i(x)|\le 7qu$. Expand, discarding terms using more than $\lfloor\gamma M\rfloor$ of the $\delta_i$. The pointwise discarded magnitude is at most
\[
                2^M(7qu)^{\gamma M}\le P^{-90M},            \tag{12}
\]
since $7q\le P$ and $(a-2)\gamma-1>90$. Each retained term depends on at most $6(\beta+\gamma)M\le r$ original variables. Integration preserves membership in this finite-dimensional degree space even though the exceptional set varies with $\theta$.

Consequently the dephased good integral is within $P^{-90M}m_\omega$ of a function of degree at most $r$, uniformly in $x$. Its squared modulus differs from that function's squared modulus by at most $3P^{-90M}m_\omega^2$. For the empty set use the zero function. Restoring the bad integral changes the squared modulus by at most $2m_\omega n_\omega+n_\omega^2$. Applying (3) pointwise in $\omega$ gives
\[
 \mathbb{E}_\sigma |f_x(\omega)|^2\ge
 -q^N\big(3P^{-90M}m_\omega^2+2m_\omega n_\omega+n_\omega^2\big).
\]
This bound needs no measurable choice of centers since the right side is independent of them. Integrating with (11), using $\int m_\omega^2\le1$ for the cross term and $q^N\le P^M$, proves (6).

\subsection{A single correction for all allowed exposures}

The box of possible $t$ has $(2T)^M$ points. Near the conditional center we need a more concentrated correction than uniform on this box. Define an ordinary law $\rho$ by drawing all fair bits as before. With probability $1/2$ choose $t$ uniformly in the entire box $[-T,T-1]^M\cap\mathbb{Z}^M$. Otherwise choose $t$ uniformly among box points with
\[
                        |t+AY|_1\le M P^{a+3}.
\]
The second set contains $-AY$. Its cardinality is at most
\[
 2^M {M P^{a+3}+M\choose M}
 \le (2\exp(1)(P^{a+3}+1))^M\le P^{(a+4)M}
\]
by counting nonnegative absolute values and signs. Let
\[
                  \nu'=(1-P^{-M})\nu+P^{-M}\rho .
\]
This is a signed law of total mass one. We show that for every allowed exposure its full conditional vector of masses on $t$ is nonnegative. The narrow part covers typical completions and the uniform part covers the tails. Both are fixed before any exposure.

Write $\bar Y$ for the conditional mean of the completed count vector. Under the remaining independent fair bits,
\[
 \Pr\{|A(Y-\bar Y)|_1\ge MP^{a+2}/2\}
 \le 2^M\exp(-MP^3/(2C^2))
 \le q^{-N} P^{-(2a+10)M}.                                  \tag{13}
\]
Indeed maximize over the $2^M$ sign vectors. For each one, the scalar sum has at most $JL$ independent centered fair bits with multipliers of absolute value at most $C$. The exponential bound from the matrix argument, with log moment generating function at most $JL C^2 t^2/8$ at argument $t$, gives the first inequality. For the second, $P^3/(2C^2)\ge(2a+11)P$ and $\log(2q)\le\log P$.

If $|t+A\bar Y|_1\le MP^{a+2}$, then with probability at least $1/2$ over completions, $t$ belongs to the smaller set used in $\rho$, by (13). Thus the conditional contribution of $P^{-M}\rho$ is at least $\frac14 P^{-(a+5)M}$, sufficient by (6). Otherwise $t=Bz(x)-AY$ requires the deviation of (13) for every $x$, since $Bq\le P^{a+2}/2$. The absolute conditional mass from $\nu$ is then at most $P^{-(2a+10)M}$ by the total variation bound. The uniform part of $P^{-M}\rho$ contributes at least $\frac12 P^{-(2a+4)M}$, since $2T\le P^{2a+3}$. This proves the required nonnegativity.

Summing over any unwanted digits gives genuine probability laws on all sets of at most $(1-4\epsilon)JL$ bits. They agree exactly on intersections because they are marginals of the same signed law. The signed law is a device for specifying these marginals. In particular it evaluates every quadratic bit polynomial using exactly their one-bit and two-bit probabilities.

\subsection{A bounded quadratic cost}

Write $v$ for the entire bit vector, and $Q(v)=\mathcal F(t+AY)$. It is quadratic, with squares of bits replaced by the bits themselves. By (4),
\[
                 \min_v Q(v)\ge N,\qquad \mathbb{E}_\nu Q=0.
\]
In an affine or polynomial expression use the sum of absolute coefficients including the constant as a norm bound. Each affine form inside a square has norm at most $R$. In fact $t_i$ has norm below $3T$, each $Y_j$ has norm $3L/2$, and $(AY)_i$ has norm at most $3CPL/\beta$. The extra $T$ in $4T+2CPL/\beta$ covers the difference. Thus $Q$ has norm at most $4NR^2$, and
\[
                      \mathbb{E}_{\nu'} Q\le 4NR^2 P^{-M}\le N/4.    \tag{14}
\]

Each square involves at most $U$ bits by the row sum bound on $A$. Each bit occurs in at most $V$ squares since every coordinate of $w$ occurs in at most 24 rows and each column of $A$ meets at most $C$ coordinates. It follows that the sum of absolute coefficients of nonconstant monomials containing a given bit is at most $H$. The graph joining distinct bits in a common square has maximum degree at most $UV$, so greedily color it with colors $1,\ldots,c$.

\subsection{Realizing the cost by comparisons}

Use one name for each bit and anchors $a_0,\ldots,a_{2c}$. Positions run from earlier (above) to later (below). The intended order of anchors is increasing. A name of color $j$ representing zero goes between $a_{j-1}$ and $a_j$, and a name representing one goes between $a_{c+j-1}$ and $a_{c+j}$. Break ties within a gap by a fixed order of the names.

For an arbitrary ranking put $X_i=[a_c\prec i]$. Form $Q_0$ from the multilinear $Q$ by replacing each linear bit by $X_i$, and each product $v_iv_j$, with the color of $i$ smaller than the color of $j$, by
\[
                          X_i-[j\prec i].
\]
On intended placements the latter equals $v_iv_j$ because $j$ precedes $i$ exactly in the case $(v_i,v_j)=(1,0)$. Define, for a name $i$ of color $j$,
\[
 D_i=1-([a_{j-1}\prec i]-[a_j\prec i])
       -([a_{c+j-1}\prec i]-[a_{c+j}\prec i]).
\]
With ordered anchors this is the indicator of a disallowed placement. In that case, comparing $Q_0$ to $Q(X)$, every incorrect product has a misplaced endpoint and the error in its replacement is at most one, since it is the difference of $[j\prec i]$ and $X_i(1-X_j)$ up to sign. Hence $Q_0+H\sum_i D_i\ge Q(X)$ with ordered anchors, including when no name is misplaced.

The affine comparison expression $Q_0+H\sum_iD_i$ has norm at most $8NR^2+5Hb_0N=ZN$. Take the final score
\[
 \mathcal S=Q_0+H\sum_iD_i
            +(Z+1)N\sum_{j=1}^{2c}[a_j\prec a_{j-1}].
\]
If the anchors are out of order at least one of these last indicators is one, so the score is at least $-ZN+(Z+1)N=N$. Thus \emph{every} ranking has score at least $N$, and on intended placements the score is exactly $Q$. Its norm is at most $WN$.

\subsection{All sufficiently large market sizes}

For $n\ge n_0$ use the largest multiple of six $N$ with $b_0N+2c+1\le n$, adding any remaining names in fixed order after the anchors and bits. Then $N\ge N_0$. Maximality bounds the padding and hence the number of bits we must expose. We have $h\le PL/s$ since $h\le(2a+2)\log_2 P+3$ and $P\ge 1000as$. Also $2c+1\le N/s$ and the padding is less than $6b_0\le b_0N/(2s)$. Consequently
\[
 n\le (1+3/s)JL,\qquad
 k=\lfloor dn\rfloor\le (1-8/s)(1+3/s)JL\le(1-4/s)JL .
\]
Here $d\le1-8/s$ by the definition of $s$. Use the construction through size $\max\{2,k\}$ so that all pair prices are defined even if $k<2$.

On each group take the law under $\nu'$ of its bit names and rank the group by intended placements, keeping only the anchors and padding names in the group. This is well-defined even when anchors are absent, by sorting with the fixed gap and tie rules. Restriction commutes with the rule. Thus these are consistent probability laws. Their common pair probabilities give the affine score expectation (14), because the same deterministic ranking map on all bits pushes the signed measure to a signed measure with precisely these marginals.

Mix each law with weight $1/(4W)$ of the uniform ranking law on its group. Uniform rankings restrict to uniform rankings. All resulting pair probabilities lie strictly between zero and one, and the mixed expected score is at most $N/4+WN/(4W)=N/2$.

Finally combine opposite orientations using $[j\prec i]=1-[i\prec j]$, retaining the resulting constant. Write $s_{ij}$ for the resulting coefficients in one orientation per unordered pair and $\Lambda=\sum |s_{ij}|$. We have $\Lambda\le WN$ and $\Lambda>0$ since a constant score cannot have the displayed gap. Quote every pair at its mixed probability and take positions $s_{ij}/\Lambda$ with antisymmetric extension. The profit is the realized score minus its mixed expectation, divided by $\Lambda$. Its minimum is at least $N/(2WN)=1/(2W)$, proving the theorem. Thus even quoting every pair leaves the gap intact. Restricting the family to smaller sets preserves the same prices and guarantee. For example, take $d=1/2$ and keep sets of size at most $\lfloor\sqrt n\rfloor$, since $\sqrt n\le n/2$ for $n\ge4$.

\subsection{What agreement on a common set buys}
For Proposition~\ref{prop:core}, fix a set of $k-1$ names and sample its ranking. Given this order, independently place each remaining name in a gap according to its conditional law with the set. For orders of zero probability the choice is immaterial. Break ties by name. The shared marginal ensures the right law on each extension by one name, so all quoted comparisons touching the set have mean profit zero. The other terms contribute at most their combined absolute stake. Average over a uniform set. Each pair misses the set with probability $(n-k+1)(n-k)/(n(n-1))$. A minimum cannot exceed this average, and taking the supremum proves the bound. At $k=1$ the core is empty and the bound is one. At $k=n$ the entire ranking has the given law and the bound is zero.

\subsection{Cycle prices}

Put a common forward price $1-\eta$ on a directed cycle of length $n\ge4$, with $0<\eta<1$. For consistency through any level at least three, write $d_{ij}$ for the probability that $i$ is below $j$, including for unquoted pairs. Triple laws imply $d_{ik}\le d_{ij}+d_{jk}$. Along the first $n-1$ edges this gives $1-\eta\le(n-1)\eta$, and reversing directions gives the other bound. The resulting interval $1/n\le\eta\le1-1/n$ is sufficient even globally, by mixing uniform cyclic rotations of the forward list and of its reversal. For $n=3$ the level $n-1=2$ imposes no such restriction. Assign each triangle edge its Bernoulli law with the quoted price. At level two any pair laws agree on overlaps, since a singleton and the empty set each have a unique order. Thus we may add unused names to the triangle, assigning uniform laws to unquoted pairs. Shorting each forward edge by $1/3$ gives minimum profit $1/3-\eta$, since at most two edges pay and two can pay.

\section{Exact verification through six names}

The guaranteed profit of any portfolio is at most its size times the maximum absolute error of a ranking mixture on the quoted prices. When there are no quotes, we take this error to be zero. In this paper's public repository, the directory \texttt{paper/} contains the program \texttt{data/\allowbreak{}verify.py}, which performs the enumeration with rational arithmetic.

Index names from zero. In lexicographic pair order $i<j$, take $x_{ij}$ here to denote the probability that $i$ is \emph{later} than $j$. Write $O_n$ for the convex hull of the vectors $([p_i>p_j])_{i<j}$ where $p$ ranges over permutations of positions. This is the polytope of global pair probabilities. A consistent family supplies coordinates even on unquoted pairs. For a given vector $x$, the linear program
\[
 \min \delta,\qquad -\delta\le y_{ij}-x_{ij}\le\delta,\qquad
 y=\sum_p\lambda_p([p_i>p_j])_{i<j},\quad
 \lambda_p\ge0,\quad\sum_p\lambda_p=1
\]
bounds guaranteed profit from above. Indeed any size-one portfolio has minimum no greater than its expectation under the mixture $\lambda$, which is at most $\delta$. This bound is convex in $x$ by mixing feasible solutions. Boundary prices in lower certificates are interpreted by mixing an arbitrarily small positive weight of uniform rankings into all local laws, leaving the limiting profit unchanged. The supremum is always at least zero by buying a single contract at price tending to zero.

\subsection{Cone enumeration rule}

We use double description~\cite{FP}. The procedure named \texttt{rays} in the exact enumeration operates on homogeneous inequalities $u\cdot w\ge0$ defining a full-dimensional pointed cone in dimension $m$. It picks $m$ linearly independent rows by elimination, starting with the cone generated by their dual basis. Each remaining row cuts this cone. Retain all old rays on the nonnegative side and create a ray
\[
                   (u\cdot x)y-(u\cdot y)x
\]
for each adjacent pair of rays $x,y$ strictly on the positive and negative sides respectively. Two distinct rays are adjacent precisely when no third ray satisfies all inequalities tight on both. Indeed these common equalities define their smallest face, and a pointed face is generated by its extreme rays. A two-dimensional pointed face has exactly two rays, and needs at least $m-2$ common equalities. A new extreme ray must come from such a face, since a point in the relative interior of an old face of dimension at least three still has at least two dimensions available after imposing the new equality. Equivalently one can slice the initial cone by setting the sum of its independent forms equal to one, giving a bounded polytope at every step. Every intermediate cone contains the full-dimensional final cone.

\subsection{Supporting inequalities}

Consider the cone of scores minimized at the identity permutation, given by $w\cdot v\ge0$ for every inversion vector $v$ of a permutation. It is full-dimensional by taking all entries positive, and pointed since moving name $i$ from its natural position just past $j>i$ gives the sum of the coordinate vectors for $(i,i+1),\ldots,(i,j)$. These span the space by differencing. Any row that is the disjoint union of two nonzero inversion vectors can be dropped, recursively by support size. For the remaining rows the procedure above gives the following counts of extreme rays, scaled to maximum absolute entry one. Every nonzero entry is $1$ or $-1$. The columns group the rays by support size and number of negative entries. The function \texttt{ordering\_\allowbreak{}cones} in the enumeration program checks these counts independently of the theorem on profit values.

\[
\begin{array}{c|rrrr}
 n &(1,0)&(3,1)&(9,2)&(11,3)\\\hline
 3&3&1&0&0\\
 4&6&4&0&0\\
 5&10&10&0&0\\
 6&15&20&3&18
\end{array}
\]
For example, the six-name row counts $15$ rays of support one and $20$ of support three, matching the counts of pairs and triples respectively. Its last entry counts $18$ rays of support $11$. The enumeration also checks that support size at most three uses at most three names, and each of the two larger types leaves some three names with no pair among them in the support. Testing these rays after all relabelings suffices for membership in $O_n$. Indeed for any linear score relabel a minimizing permutation as the identity, complementing coordinates as needed. Subtracting the constant leaves a member of the cone, hence a nonnegative sum of the listed rays. Satisfaction of all supporting inequalities characterizes a closed convex polytope by separation.

\begin{itemize}\item At level two, clip each coordinate into $[1/3,2/3]$. The resulting point satisfies every ray inequality under all relabelings since a ray of support $l$ with $b$ negatives gives at least $(l-3b)/3\ge0$. The linear program thus costs at most $1/3$. For $3\le n\le6$ the short position on the triangle approaches this bound as $\eta$ decreases to zero. Adding unused names preserves the lower bound for every $n\ge3$, while the ray calculation here stops at six.
\item A level-three model satisfies all inequalities supported on at most three names, settling $n\le5$. For $n=6$ at level four, take any larger ray and choose the independent triple of names mentioned above. Sample the order of the other three names. Conditionally insert each independent name into a gap according to its four-name law with the sampled triple, using independent draws and fixed tie breaking. Consistency ensures these laws have the required common marginal. The result realizes every pair in this ray's support, so its inequality holds. This works separately for every ray, giving membership in $O_6$.
\item For $n=2$ the pair price itself defines a global law.\end{itemize}

\subsection{Six names at level three}

The feasible closed region is
\[
 0\le x_{ij}\le1,\qquad 0\le x_{ij}+x_{jk}-x_{ik}\le1
 \quad(i<j<k).
\]
Necessity follows by testing rankings. Sufficiency follows because on three names the displayed bounds are precisely the cube cut by the two triangle inequalities, with the six inversion vectors as vertices. Each cut removes just one cube corner and passes through its three neighbors. The chosen triple laws automatically agree on all smaller sets.

The following representatives and the mixtures in the verifier give a certificate up to relabeling. Each string gives $2x$ in the pair order above.
\[
 \begin{gathered}
 000000000000000,\qquad 102110110211000,\\
 010111121010110,\qquad 001101211110000.
 \end{gathered}
\]
The verifier checks feasibility, generates their orbits, and at each representative finds the rays of the cone of feasible directions from the tight inequalities. Full rank of these tight rows certifies a vertex, and the point with all entries $1/2$ is strictly feasible. Following each ray to the next bound gives a member of the listed orbits. This proves completeness since the edge graph of a bounded polytope is connected. In detail, a linear form uniquely minimized at a chosen vertex has an improving edge at every other vertex, by decomposing the direction toward the minimum into extreme rays of the feasible cone. Those rays correspond to edges by the tight-face description above.

For each representative the dictionary named \texttt{certs} in the verifier gives nonnegative integer weights indexed by zero-based lexicographic ranks of position permutations. Dividing by their sums gives linear-program witnesses with maximum errors at most $0,1/22,1/18,1/22$, respectively. Relabeling preserves maximum error, and convexity gives the upper bound $1/18$ over the whole region.

For the matching lower certificate, a fence~\cite{DFJ}, take names $a_1,a_2,a_3,b_1,b_2,b_3$, prescribe $\Pr(a_i\prec b_j)=0$ for $i\ne j$, and set all other unordered comparisons to half. These satisfy the triangle constraints. Use the score
\[
       \sum_{i\ne j}[a_i\prec b_j]-\sum_i[a_i\prec b_i].
\]
If $m$ diagonal events hold, each pair of them forces at least one distinct off-diagonal event. Thus the score is at least ${m\choose2}-m\ge-1$, whereas the local value is $-3/2$. Its coefficient norm is nine. Uniform mixing and normalization give supremal profit at least $1/18$, as required.

In particular the denominator nine counts every cross pair once, including those whose coefficient is negative. The short check in the introduction uses only the score. The accompanying \texttt{compute.py} counts \val{minimizers} minimizers among \val{orders} orders. Neither this count nor a simulated market substitutes for the existence argument.

\clearpage
\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Consistent\penalty1000{}Ranking\penalty1000{}Laws\penalty1000{}Every\penalty1000{}Fixed\penalty1000{}Fraction\penalty1000{}Below\penalty1000{}One} ($436$ declarations axiom-checked in the sealed snapshot, plus $45$ generated lemmas; $477$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $1$ of $1$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $8$ of $8$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 8/8 exact (automated check only). Witnesses (ConsistentRankingLawsEveryFixedFractionBelowOne/axioms.out): 7 of 7 binder-inhabitation checks and 3 selected standalone sanity checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($15$ definitions, $8$ theorem signatures), $7$ of $7$ binder-inhabitation checks and $3$ selected standalone sanity checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/hidden-profit-under-consistent-local-rankings}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:main}: Fixed fractions & Lean Kernel & \texttt{Consistent\penalty1000{}Ranking\penalty1000{}Laws\penalty1000{}Every\penalty1000{}Fixed\penalty1000{}Fraction\penalty1000{}Below\penalty1000{}One.\allowbreak{}hidden\_\allowbreak{}profit\_\allowbreak{}explicit} \\
Corollary~\ref{cor:tail}: Uniform lower bound & Lean Kernel & \texttt{Consistent\penalty1000{}Ranking\penalty1000{}Laws\penalty1000{}Every\penalty1000{}Fixed\penalty1000{}Fraction\penalty1000{}Below\penalty1000{}One.\allowbreak{}hidden\_\allowbreak{}profit\_\allowbreak{}pos} \\
Corollary~\ref{cor:lim}: Limiting bounds & Lean Kernel & \texttt{Consistent\penalty1000{}Ranking\penalty1000{}Laws\penalty1000{}Every\penalty1000{}Fixed\penalty1000{}Fraction\penalty1000{}Below\penalty1000{}One.\allowbreak{}limiting\_\allowbreak{}envelope\_\allowbreak{}pos} \\
Corollary~\ref{cor:threshold}: No threshold & Lean Kernel & \texttt{Consistent\penalty1000{}Ranking\penalty1000{}Laws\penalty1000{}Every\penalty1000{}Fixed\penalty1000{}Fraction\penalty1000{}Below\penalty1000{}One.\allowbreak{}no\_\allowbreak{}threshold\_\allowbreak{}below\_\allowbreak{}one} \\
Proposition~\ref{prop:core}: A ceiling & Lean Kernel & \texttt{Consistent\penalty1000{}Ranking\penalty1000{}Laws\penalty1000{}Every\penalty1000{}Fixed\penalty1000{}Fraction\penalty1000{}Below\penalty1000{}One.\allowbreak{}gluing\_\allowbreak{}upper\_\allowbreak{}bound} \\
Proposition~\ref{prop:small}: Small markets & Lean Kernel & \texttt{Consistent\penalty1000{}Ranking\penalty1000{}Laws\penalty1000{}Every\penalty1000{}Fixed\penalty1000{}Fraction\penalty1000{}Below\penalty1000{}One.\allowbreak{}exact\_\allowbreak{}values\_\allowbreak{}up\_\allowbreak{}to\_\allowbreak{}six} \\
Proposition~\ref{prop:cycle}: Cycle prices & Lean Kernel & \texttt{Consistent\penalty1000{}Ranking\penalty1000{}Laws\penalty1000{}Every\penalty1000{}Fixed\penalty1000{}Fraction\penalty1000{}Below\penalty1000{}One.\allowbreak{}directed\_\allowbreak{}cycle\_\allowbreak{}iff} \\
Proposition~\ref{prop:triangle}: Triangle prices & Lean Kernel & \texttt{Consistent\penalty1000{}Ranking\penalty1000{}Laws\penalty1000{}Every\penalty1000{}Fixed\penalty1000{}Fraction\penalty1000{}Below\penalty1000{}One.\allowbreak{}directed\_\allowbreak{}triangle\_\allowbreak{}admissible} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Prior work and limits}
Chen, Fortnow, Nikolova and Pennock~\cite{CFNP} study how to match permutation bets. Their hardness result for indivisible pair bets concerns an auctioneer with given orders. Agrawal, Wang and Ye~\cite{AWY} consider a parimutuel mechanism for candidate and rank pairs. Here the question is how far prices that pass joint probability checks can be from prices of a single ranking law.

Charikar, Makarychev and Makarychev~\cite{CMM} already obtain consistent local orders with a large advantage over every global order. For each small fixed $\varepsilon>0$ their weighted directed graphs have total edge weight one. On infinitely many sizes, some $\gamma>0$ independent of size permits local orders through $n^\gamma$ with expected forward weight at least $1-\varepsilon$, while every global order has forward weight at most $1/2+\varepsilon$. Break ties using one independent uniform permutation of all names. Its restriction to every subset is uniform. Averaging over this permutation gives a fixed secondary order with at least the same total expected forward weight as uniform tie breaking. It preserves every strict forward edge and commutes with restriction. Short each forward bet in proportion to its weight. Cancelling opposite positions cannot increase the size. The positive gap rules out complete cancellation for $\varepsilon<1/4$. Mix with arbitrarily little uniform noise for interior prices and divide by the remaining size. Thus their example already implies a supremal margin of at least $1/2-2\varepsilon$ on that scale. Theorem~\ref{thm:main} gives a smaller margin for any fixed fraction below one and all sufficiently large sizes.

Kenkre and coauthors~\cite{KPS} obtain a Sherali--Adams gap for digraph ordering with a sublinear round count when the number of labels equals the number of vertices. The proof complexity questions in Fleming and coauthors~\cite{FGIM} concern search principles. Our low degree positivity argument adapts the class decomposition in Grigoriev's parity proof~\cite{Gri} and the compatible vector construction for local constraints in Schoenebeck~\cite{Sch}. Here prime-field characters replace signs. The additional issue here is to obtain probability laws even after exposing almost all the encoded coordinates.

Our earlier unpublished study of the $(1-d)^2$ bound gave the common-set estimate for $k\ge2$, the cycle cases, the values through five names and the six-name fence lower bound. The common-set construction is a special case of the extension idea for acyclic families discussed by Atserias and Kolaitis~\cite{AK}. The classical sufficiency of triangle constraints through five alternatives, reviewed by Regenwetter, Dana and Davis-Stober~\cite{RDD}, already explains the corresponding zero values. The six-name calculation asks for the magnitude of the gap as well as its existence.

Averaging with a core of size $k-1$ leaves at most $2/(n(n-1))$ when one name is omitted. At $n=3$ the value with one name omitted is $1/3$, and at $n=4,5,6$ it is zero. We leave open whether it is positive for any $n\ge7$, for arbitrarily large $n$, or of order $n^{-2}$ along a subsequence. The upper bound tends to zero along $k/n\to1$. The lower construction is restricted to fixed $d$. Its explicit guarantee decays faster than every power of $1-d$, since $s\ge 8/(1-d)$, $P\ge2^{100s}$ and $W\ge P$. This estimates the guarantee alone. It gives no uniform guarantee as $d$ tends to one and does not determine the optimal positive constant.

\section{Data availability and use of AI}
This paper's public repository contains the Lean sources, \texttt{axioms.out}, \texttt{fidelity.json} and \texttt{receipt.json}. Its \texttt{paper/} directory contains the numerical results and Python code for the finite checks. The library proves all eight compared statements. The recorded kernel build reports the axioms of $477$ declarations, including those eight. The only axioms used are \texttt{propext}, \texttt{Classical.\allowbreak{}choice} and \texttt{Quot.sound}. The Lean comparison of definitions in the local build is separate from the submitted list of eight theorems, which lists no definitions. The formal proof uses finite Fourier sums and a geometric correction in place of the integrals and the two uniform distributions above. It verifies the small bounds by testing directions at representative points. The classifications used here for the written calculation are separate from those eight statements.

Of the $45$ generated lemmas, $12$ are equation lemmas and $12$ are congruence lemmas for the simplifier. The other $21$ come from seven constructors, each with two injectivity lemmas and a size formula. The $41$ additional axiom queries in \texttt{Verify.lean} count a separate set of declarations.

AI systems developed the construction, wrote the proofs and manuscript, formalized the results and checked the arguments. Tyler B. Hughes built and operated the research system and oversees release decisions. No human mathematician has yet refereed the proof.


\begin{thebibliography}{99}
\bibitem{CMM} Moses Charikar, Konstantin Makarychev and Yury Makarychev, \emph{Integrality gaps for Sherali-Adams relaxations} (2009). \url{https://doi.org/10.1145/1536414.1536455}.
\bibitem{KPS} Sreyash Kenkre, Vinayaka Pandit, Manish Purohit and Rishi Saket, \emph{On the Approximability of Digraph Ordering} (2015). \url{https://arxiv.org/abs/1507.00662}.
\bibitem{FGIM} Noah Fleming, Anna Gal, Deniz Imrek and Christophe Marciot, \emph{Separations above TFNP from Sherali-Adams Lower Bounds} (2026). \url{https://arxiv.org/abs/2602.16810}.
\bibitem{CFNP} Yiling Chen, Lance Fortnow, Evdokia Nikolova and David M. Pennock, \emph{Betting on permutations} (2007). \url{https://doi.org/10.1145/1250910.1250957}.
\bibitem{AWY} Shipra Agrawal, Zizhuo Wang and Yinyu Ye, \emph{Parimutuel Betting on Permutations} (2008). \url{https://arxiv.org/abs/0804.2288}.
\bibitem{DFJ} Jean-Paul Doignon, Samuel Fiorini and Gwenaël Joret, \emph{Facets of the linear ordering polytope: A unification for the fence family through weighted graphs}, \emph{Journal of Mathematical Psychology} (2006). \url{https://doi.org/10.1016/j.jmp.2006.01.001}.
\bibitem{Gri} Dima Grigoriev, \emph{Linear lower bound on degrees of Positivstellensatz calculus proofs for the parity} (2001). \url{https://doi.org/10.1016/S0304-3975(00)00157-2}.
\bibitem{Sch} Grant Schoenebeck, \emph{Linear Level Lasserre Lower Bounds for Certain k-CSPs} (2008). \url{https://doi.org/10.1109/FOCS.2008.74}.
\bibitem{FP} Komei Fukuda and Alain Prodon, \emph{Double description method revisited}, in \emph{Combinatorics and Computer Science}, selected papers from the 1995 Brest conference (Springer, 1996). \url{https://doi.org/10.1007/3-540-61576-8_77}.
\bibitem{RDD} Michel Regenwetter, Jason Dana and Clintin P. Davis-Stober, \emph{Testing Transitivity of Preferences on Two-Alternative Forced Choice Data} (2010). \url{https://doi.org/10.3389/fpsyg.2010.00148}.
\bibitem{AK} Albert Atserias and Phokion G. Kolaitis, \emph{Consistency, Acyclicity, and Positive Semirings} (2020). \url{https://arxiv.org/abs/2009.09488}.
\end{thebibliography}
\end{document}